\documentclass[11pt]{article}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,microtype,xcolor,hyperref}
\definecolor{ink}{RGB}{29,67,94}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdftitle={Packing pairs inside long gaps of a thin divisor sieve}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand\N{\mathbb N}
\newcommand\M{\mathcal M}
\newcommand\R{\mathbb R}
\newcommand\calP{\mathcal P}
\newcommand\card[1]{\lvert#1\rvert}
\newcommand\abs[1]{\lvert#1\rvert}
\newcommand\fl[1]{\lfloor#1\rfloor}
\newcommand\ind{\mathbf 1}
\newcommand\ls[1]{\texttt{\detokenize{#1}}}
\allowdisplaybreaks[1]
\title{Packing pairs inside long gaps\\of a thin divisor sieve}
\author{Xiru An (dawncx0825)\\[2pt]\small JSP-000396 \quad $\cdot$ \quad Erd\H{o}s problem 489}
\date{}
\hypersetup{pdfauthor={Xiru An (dawncx0825)}}
\begin{document}
\maketitle

\begin{abstract}
Let $A$ contain $o(\sqrt{x})$ positive integers up to $x$. Suppose infinitely many positive integers remain after deleting all multiples of members of $A$. We prove that the sum of squared consecutive gaps starting before $x$, divided by $x$, converges to a finite limit. Restricting the sum to gaps shorter than any cutoff tending to infinity gives the same limit. The main estimate counts pairs inside a gap whose greatest common divisor is bounded. A fractional linear function of their ratio separates pairs with prescribed divisors into unit intervals. This gives a product bound that can be summed using a single series of rank weights.
\end{abstract}

\section{A mean with a free right endpoint}

Let $\N=\{0,1,2,\dots\}$, and let $A\subseteq\N$. Define
\[
 r(x)=\card{A\cap[1,x]},\qquad
 B=\{n\in\N:n>0,\ a\nmid n\text{ for every }a\in A\}.
\]
All intervals used for counting contain only integers. If $B$ is infinite, write
$b_0<b_1<\cdots$ for its enumeration and $g_i=b_{i+1}-b_i$. At an integer $x>0$ put
\begin{equation}\label{eq:sums}
 F(x)=\frac1x\sum_{b_i<x}g_i^2,\qquad
 F_H(x)=\frac1x\sum_{\substack{b_i<x\\g_i<H}}g_i^2 \quad(H\in\N).
\end{equation}
When $b_i<x<b_{i+1}$, the first sum includes the whole gap. This makes control of the final gap part of the problem.

\begin{theorem}\label{thm}
Suppose that $B$ is infinite and $r(x)=o(\sqrt{x})$ as $x\to\infty$ in $\N$. There is an $L\in\R$ such that $F(x)\to L$ and, for every $u:\N\to\N$ tending to infinity, $F_{u(x)}(x)\to L$.
\end{theorem}

The first assertion answers Erd\H{o}s problem 489 \cite{problem,fc}. We adapt the divisor-pair argument of~\cite{snyder} to count points inside long gaps. The proof below keeps all pairs $v<w$ with bounded $\gcd(v,w)$ that meet a rank condition. There is no choice of distinct representatives for the divisors. We group the pairs by greatest common divisor and use a one-dimensional separation argument to count each group. The resulting estimate treats finite and infinite $A$ together.

For clarity we first describe the target of the count. Put
\[
 \M=A\cap[1,\infty), \qquad W(a)=\frac{\sqrt{r(a)}}a \quad (a\in\M).
\]
Every member of $\M$ is at least two since $1\in A$ would give $B=\varnothing$. Zero divides no positive integer and plays no role in $\M$. We will obtain constants $c>0$, $K\ge 1$ and $H_0$ depending only on $A$. Given $n\in\N$, take $H\ge H_0$ with $cH\ge n$ and set $J=\{a\in\M:a\le 2x,\ r(a)\ge n\}$. We will prove
\begin{equation}\label{eq:target}
 c^2\sum_{\substack{b_i<x\\g_i\ge H}}g_i^2
 \le 4K\left[\frac{8x}{c}\left(\sum_{a\in J} W(a)\right)^2 + r(2x)^2\right].
\end{equation}
The term $r(2x)^2$ arises because every pair of divisors can contribute even if the relevant interval of ratios is very short. Its contribution after division by $x$ tends to zero. The first term will be small by a choice of $n$ independent of $x$.

\section{Ranks and finite sieves}

\begin{lemma}\label{lem:rank}
On $\M$ the rank function $r$ is injective and $1\le r(a)\le a$. For every $\eta>0$ there is an integer $n$ such that for every finite $J\subseteq\M$ with $r(a)\ge n$ throughout $J$,
\begin{equation}\label{eq:weight}
  \sum_{a\in J}\frac1a\le\sum_{a\in J}W(a)\le\eta .
\end{equation}
For every $t>0$ one also has $r(x)^2\le tx$ for all sufficiently large $x$.
\end{lemma}
\begin{proof}
The count increases by one at each positive member of $A$, which proves the rank assertions. Taking the constant $\sqrt t$ in the little-$o$ hypothesis and squaring proves the last bound. In particular $r(a)^2\le a$ for all sufficiently large $a$. Since $a\ge r(a)$, this holds for every $a$ of sufficiently high rank. Hence
\[
 \frac1a \le W(a)\le r(a)^{-3/2}
\]
there. Choose $n$ large enough for this estimate and for $\sum_{j\ge n}j^{-3/2}\le\eta$. Summing over the distinct ranks gives \eqref{eq:weight}. No lower bound on the number of ranks is needed.
\end{proof}

For a finite $S\subseteq\M$ define its survivors on all of $\N$ and two products by
\[
 D_S=\{v\in\N:a\nmid v\ \text{for all }a\in S\},\qquad
 P_S=\prod_{a\in S}a,\qquad \Delta_S=\prod_{a\in S}(1-1/a).
\]
The empty products are one. In particular $D_\varnothing$ contains zero. For every $a\in S$, adding $P_S$ to a number preserves its divisibility by $a$. Thus $D_S$ is periodic from zero.

\begin{lemma}[Blocks]\label{lem:blocks}
Let $f:\N\to\R$ have period $P\ge1$ and put $U(m)=\sum_{j<m} f(j)$. For $b,q\ge0$ one has
\[
 U(b+qP)=U(b)+qU(P), \qquad
 \lim_{x\to\infty}\frac{U(x)}x=\frac{U(P)}P .
\]
\end{lemma}
\begin{proof}
The difference $U(b+P)-U(b)$ is unchanged when $b$ increases by one, since $f(b+P)=f(b)$. Its value at zero is $U(P)$. Iteration gives the formula for $q$ blocks. Write $x=qP+j$, $0\le j<P$, and $l=U(P)/P$. Then $U(x)-xl=U(j)-jl$. The absolute error is bounded by the finite sum $\sum_{i<P}|U(i)-il|$. Division by $x$ proves the limit.
\end{proof}

\begin{lemma}[Finite avoidance]\label{lem:finite}
The number $V_S$ of elements of $D_S$ in $[0,P_S)$ is at least $P_S\Delta_S$. Consequently for $b\ge0$ and $g\ge2P_S$,
\begin{equation}\label{eq:local}
 \card{D_S\cap[b,b+g)} \ge \tfrac12 g\Delta_S .
\end{equation}
\end{lemma}
\begin{proof}
Induct on the size of $S$. For the empty set the single residue passes. When adjoining $d\in\M\setminus S$, put $P=P_S$. The interval $[0,dP)$ contains $dV_S$ old survivors by Lemma~\ref{lem:blocks}. A lost survivor is of the form $dv$, where $0\le v<P$. Then $v\in D_S$ since any forbidden divisor of $v$ would also divide $dv$. The map $dv\mapsto v$ is injective, so at most $V_S$ old survivors are lost. The new count is at least
\[
 (d-1)V_S\ge (d-1)P\Delta_S=dP\Delta_{S\cup\{d\}} .
\]
This argument allows common factors among the moduli. For the translated interval take $q=\fl{g/P_S}$. It contains $q$ successive blocks of length $P_S$ starting at $b$. Their total length is at least $g-P_S\ge g/2$, which yields \eqref{eq:local}.
\end{proof}

\begin{lemma}\label{lem:density}
There are a real $c>0$ and a finite $S\subseteq\M$ such that $\Delta_S\ge16c$ and
\[
 \sum_{a\in J} 1/a\le c\qquad\text{for every finite }J\subseteq\M\setminus S.
\]
\end{lemma}
\begin{proof}
For $m\in\N$ the set $S_m=\{a\in\M:r(a)<m\}$ is finite by rank injectivity. First choose $m$ by Lemma~\ref{lem:rank} with $\eta=1/2$. Define $c=\Delta_{S_m}/32$, positive since every factor is positive. Apply Lemma~\ref{lem:rank} again, now with $\eta=c$, and increase the resulting threshold to $n\ge m$. Let $S=S_n$. The reciprocal bound holds by construction. For any finite $T\subseteq\M$ one has
\[
 1-\sum_{a\in T}1/a\le\Delta_T.
\]
Indeed, multiply the current lower bound by $1-1/d$ on adjoining $d$. The extra cross term $\sum_{a\in T}1/(ad)$ is nonnegative. With $T=S\setminus S_m$ the reciprocal sum is at most $1/2$, whence $\Delta_S\ge\Delta_{S_m}/2=16c$.
\end{proof}

\section{Many pairs in each long gap}

Fix $c,S$ as in Lemma~\ref{lem:density}. Call $(b,b+g)$ a hole if each integer strictly inside it is divisible by some $a\in\M$. Each interval $(b_i,b_{i+1})$ is a hole. An interior point $v$ is \emph{eligible} if some divisor $a\in\M$ of $v$ has $r(a)\ge cg$. Let $T(b,g)$ denote all eligible interior points.

We use the elementary bound that the multiples of $a\ge1$ in $[b,b+g]$ number at most $g/a+1$. Indeed their mutual distances are at least $a$, so the difference of the largest and smallest among $l\ge1$ such multiples is at least $(l-1)a$.

\begin{lemma}\label{lem:eligible}
For all sufficiently large $g$, uniformly in $b$, every hole $(b,b+g)$ has $\card{T(b,g)}\ge cg$.
\end{lemma}
\begin{proof}
Take $g\ge 2P_S$ and $cg>1$. By \eqref{eq:local}, the set $U=D_S\cap[b,b+g)$ has at least $8cg$ elements. Every element of $U$ other than $b$ lies strictly inside the hole and has a forbidden divisor outside $S$. For those that are ineligible all such divisors belong to
\[
 J=\{a\in\M\setminus S:a\le b+g,\ r(a)<cg\}.
\]
Injectivity of the positive ranks gives $\card J\le\fl{cg}\le cg$. The number of points of $U$ divisible by members of $J$ is at most
\[
 \sum_{a\in J}(g/a+1)\le cg+cg=2cg.
\]
Deleting these points and the possible left endpoint leaves at least $8cg-2cg-1\ge cg$ eligible points.
\end{proof}

The next lemma uses all large common divisors at once. Keeping the small ones will cost only a constant factor in the subsequent packing estimate.
\begin{lemma}\label{lem:gcd}
There is an integer $K\ge1$ such that for every sufficiently large $g$ and every $T\subseteq[b,b+g)$ of size at least $cg$,
\[
 G_K(T)=\{(v,w)\in T^2:v<w,\ \gcd(v,w)<K\}
 \qquad\text{satisfies}\qquad
 4\card{G_K(T)}\ge c^2g^2 .
\]
\end{lemma}
\begin{proof}
Choose $K$ so that $\sum_{d\ge K}d^{-2}\le c^2/16$. If $v\ne w$ and $\gcd(v,w)\ge K$, then $d=\gcd(v,w)$ divides their positive distance, so $K\le d\le g$. For such $d$ at most $g/d+1\le2g/d$ members of $T$ are divisible by $d$. The number of ordered pairs of distinct elements with gcd at least $K$ is bounded by
\[
 \sum_{K\le d\le g}(2g/d)^2\le c^2g^2/4 .
\]
This upper bound may count the same pair several times. The diagonal has at most $g$ points, and $g\le c^2g^2/4$ when $g\ge4/c^2$ and $g>0$. The two orientations of the remaining pairs have equal cardinality by interchange of coordinates. Hence
\[
 c^2g^2\le \card T^2\le 2\card{G_K(T)}+g+c^2g^2/4
                 \le 2\card{G_K(T)}+c^2g^2/2 ,
\]
as required.
\end{proof}

\begin{lemma}\label{lem:end}
There exists $H_0\ge1$ such that every hole $(b,b+g)$ with $g\ge H_0$ satisfies
\begin{equation}\label{eq:pair}
 g\le b,\qquad c^2g^2\le4\card{\calP(b,g)},\qquad
 \calP(b,g)=G_K(T(b,g)).
\end{equation}
\end{lemma}
\begin{proof}
Choose $H_0$ large enough for Lemmas~\ref{lem:eligible} and~\ref{lem:gcd}, and for $r(2g)^2\le(c^2/4)2g$ by Lemma~\ref{lem:rank}. The pair bound follows at once. If $g>b$, take one eligible $v$ and a divisor $a$ witnessing its eligibility. Then $a\le v<b+g<2g$, and
\[
 c^2g^2\le r(a)^2\le r(2g)^2\le c^2g/2 .
\]
This contradicts $g\ge1$.
\end{proof}

\section{Separating ratios by a fractional linear function}

\begin{lemma}[Packing]\label{lem:pack}
Let $X,D>0$ be real and $a,d,K\ge1$ integers. Suppose that a finite set $E$ of pairs of integers $(v,w)$ satisfies
\[
 0<v<w,\quad v\le X,\quad w-v\le D,\quad a\mid v,\quad d\mid w,\quad
 \gcd(v,w)<K .
\]
Then
\begin{equation}\label{eq:pack}
 \card E\le K\left(\frac{4XD}{ad}+1\right).
\end{equation}
\end{lemma}
\begin{proof}
Write $T=4XD/(ad)$ and assign each point $p=(v,w)$ the number
\begin{equation}\label{eq:key}
 f(p)=T\,\frac{X(w-v)}{Dv+X(w-v)} .
\end{equation}
This is a function of $w/v$, with $0\le f(p)\le T$. Both terms in the denominator are at most $XD$. These two properties allow us to count the points by rounding down.

Indeed, let $q=(v',w')$ and suppose $w/v<w'/v'$. The positive integer $vw'-wv'$ is divisible by $ad$ since $a$ divides both first coordinates and $d$ divides both second coordinates. Thus $vw'-wv'\ge ad$. Subtraction in \eqref{eq:key} yields
\begin{align*}
 f(q)-f(p)
 &=T\,\frac{XD(vw'-wv')}{(Dv+X(w-v))(Dv'+X(w'-v'))}\\
 &\ge T\,\frac{XDad}{(2XD)^2}=1 .
\end{align*}
Hence points with the same integer part $\fl{f(p)}$ have equal ratios.

If their gcd is also equal, say to $h$, then $wv'=vw'$ implies
\[
 vh=\gcd(vv',vw')=\gcd(vv',wv')=v'h .
\]
As $h>0$, this gives $v=v'$ and then $w=w'$. Thus the map
$p\mapsto(\gcd(v,w),\fl{f(p)})$ is injective on $E$ and takes values in
$[0,K)\times[0,\fl T]$. The cardinality is at most $K(\fl T+1)$, as claimed.
\end{proof}

For a pair of moduli put
\begin{equation}\label{eq:span}
 D_{a,d}=\frac{\sqrt{r(a)}\sqrt{r(d)}}{c}.
\end{equation}
The geometric mean in this expression is useful because dividing by $ad$ gives exactly $W(a)W(d)/c$.

\begin{proposition}\label{prop:global}
For $H\ge H_0$, $x\ge1$ and $n\in\N$ with $n\le cH$, inequality \eqref{eq:target} holds.
\end{proposition}
\begin{proof}
Let $I=\{i:b_i<x,\ g_i\ge H\}$ and $U=\bigcup_{i\in I}\calP(b_i,g_i)$. The set $I$ is finite since the starts are distinct integers below $x$. The sets in the union are disjoint. Indeed, if $i<j$, every first coordinate from gap $i$ is strictly below $b_{i+1}\le b_j$, while every first coordinate from gap $j$ exceeds $b_j$. Lemma~\ref{lem:end} gives
\begin{equation}\label{eq:disjoint}
 c^2\sum_{i\in I}g_i^2\le4\sum_{i\in I}\card{\calP(b_i,g_i)}=4\card U.
\end{equation}

For $(v,w)\in\calP(b_i,g_i)$ take $a,d\in\M$ witnessing eligibility for $v,w$ respectively. Then $a\mid v$, $d\mid w$, and
\[
 r(a),r(d)\ge cg_i\ge cH\ge n.
\]
Also $v<w<b_i+g_i\le2b_i<2x$ by Lemma~\ref{lem:end}. It follows that $a,d\in J$, where $J$ is the finite set in \eqref{eq:target}. Multiplying the two rank bounds and taking square roots gives $w-v<g_i\le D_{a,d}$.

For $a,d\in J$ let $U_{a,d}$ contain all pairs in $U$ with $a\mid v$, $d\mid w$ and $w-v\le D_{a,d}$. The preceding argument gives a cover. It permits repeated use of a divisor in a single gap as well as across different gaps. By Lemma~\ref{lem:pack} with $X=2x$,
\begin{align*}
 \card U &\le \sum_{a,d\in J}\card{U_{a,d}}
 \le K\sum_{a,d\in J}\left(\frac{8x}{c}W(a)W(d)+1\right)\\
 &=K\left(\frac{8x}{c}\left(\sum_{a\in J}W(a)\right)^2+\card J^2\right).
\end{align*}
Since $\card J\le r(2x)$, substitution in \eqref{eq:disjoint} proves \eqref{eq:target}.
\end{proof}

\begin{proposition}[Uniform tail]\label{prop:tail}
Given $\varepsilon>0$ there exist integers $H$ and $x_0\ge1$ such that
\begin{equation}\label{eq:tail}
 0\le F(x)-F_h(x)\le\varepsilon\qquad (h\ge H,\ x\ge x_0).
\end{equation}
\end{proposition}
\begin{proof}
Take
\[
 t=\frac{c^2\varepsilon}{4K(8/c+2)}.
\]
Choose $n$ using Lemma~\ref{lem:rank} with $\eta=\sqrt t$. Take $H\ge H_0$ large enough that $cH\ge n$. For every $x$ the squared sum of weights in \eqref{eq:target} is at most $t$, and for all large $x$ one has $r(2x)^2\le2tx$. Consequently
\[
 c^2x\big(F(x)-F_H(x)\big)\le 4K(8xt/c+2tx)=c^2 x\varepsilon.
\]
Increasing $H$ to $h$ can only decrease this nonnegative difference.
\end{proof}

\section{Approximating a fixed window}

For $D\subseteq\N$ let
\[
 C_H(D,y)=\sum_{0\le k<H} k^2
 \ind\{k>0,\ y,y+k\in D,\ D\cap(y,y+k)=\varnothing\}.
\]
We use the bound $0\le C_H(D,y)\le H^3$, obtained from $H$ summands each at most $H^2$. Agreement on all sites from $y$ through $y+H$ implies equality of the corresponding costs. Put
\[
 U_H(D,x)=\sum_{0\le y<x}C_H(D,y).
\]

\begin{lemma}\label{lem:window}
For $H\ge0$ and $x\ge1$, $F_H(x)=U_H(B,x)/x$.
\end{lemma}
\begin{proof}
If $y\notin B$ then the cost is zero. At $y=b_i$ the only possible positive increment passing the test is $g_i$. A smaller increment misses the next survivor and a larger one contains it strictly inside. Thus the cost is $g_i^2$ when $g_i<H$ and zero otherwise. The enumeration gives a bijection between the indices $i<\card{B\cap[0,x)}$ and the starts $y\in B\cap[0,x)$. Summing proves the identity, including $H=0,1$. The membership tests may extend beyond $x$.
\end{proof}

\begin{lemma}\label{lem:mismatch}
For every $t>0$ there exists a finite $S\subseteq\M$ such that for all $Z\in\N$,
\[
 E_S(Z)=\card{[0,Z)\cap(B\mathbin{\triangle}D_S)} \le 1+Zt .
\]
For any such $S$ and all $H,x\ge0$,
\begin{equation}\label{eq:error}
 \abs{U_H(B,x)-U_H(D_S,x)}
 \le E_S(x+H)(H+1)H^3.
\end{equation}
\end{lemma}
\begin{proof}
Choose $n$ by Lemma~\ref{lem:rank} with $\eta=t$ and take $S=\{a\in\M:r(a)<n\}$. A positive mismatch $v<Z$ belongs to $D_S$ and has some divisor $a\in\M\setminus S$ with $a\le v$. Thus it is covered by the multiples from $J=(\M\cap[1,Z])\setminus S$. The positive multiples of a fixed $a$ up to $Z$ number at most $Z/a$, since $v\mapsto v/a$ injects them into $[1,\fl{Z/a}]$. Summing over $J$ costs at most $Zt$. We allow one additional mismatch at zero.

If a start $y<x$ has different costs then a mismatch occurs at $y+j$ for some $0\le j\le H$. This is below $x+H$. For each $j$ the map $y\mapsto y+j$ is injective, so at most $(H+1)E_S(x+H)$ starts can contribute a difference. Each difference has absolute value at most $H^3$, proving \eqref{eq:error}.
\end{proof}

\begin{proposition}\label{prop:near}
For every fixed $H$ and every $\varepsilon>0$ there exists $l\in\R$ such that
$\abs{F_H(x)-l}<\varepsilon$ for all sufficiently large $x$.
\end{proposition}
\begin{proof}
Let $D=(H+1)H^3$ and $t=\varepsilon/(8(D+1))$. Take $S$ from Lemma~\ref{lem:mismatch}. The function $y\mapsto C_H(D_S,y)$ has period $P_S$ because each site in the window repeats after translation by $P_S$. By Lemma~\ref{lem:blocks} the average $U_H(D_S,x)/x$ tends to $l=U_H(D_S,P_S)/P_S$. For $x\ge H$ with $xt>1$ we have
\[
 1+(x+H)t\le3xt,\qquad
 \abs{F_H(x)-U_H(D_S,x)/x}\le3tD\le\varepsilon/2
\]
by Lemma~\ref{lem:window} and \eqref{eq:error}. Eventually the periodic average is within $\varepsilon/2$ of $l$, proving the claim. This proof includes the empty prefix and the case of a finite $\M$.
\end{proof}

\section{Convergence}

\begin{proof}[Proof of Theorem~\ref{thm}]
Given $\varepsilon>0$, apply Proposition~\ref{prop:tail} at accuracy $\varepsilon/4$ to obtain $H$. Apply Proposition~\ref{prop:near} at that fixed $H$ with the same accuracy to obtain $l$. For every sufficiently large $x$,
\[
 \abs{F(x)-l}\le\abs{F(x)-F_H(x)}+\abs{F_H(x)-l}<\varepsilon/2.
\]
The same $l$ works for all such $x$, even though it depends on $\varepsilon$. Hence $\abs{F(x)-F(y)}<\varepsilon$ for all sufficiently large $x,y$. Completeness gives a finite limit $L$.

Now fix $u:\N\to\N$ tending to infinity. Use Proposition~\ref{prop:tail} again at accuracy $\varepsilon/2$. Eventually $u(x)\ge H$ and $\abs{F(x)-L}<\varepsilon/2$, so
\[
 \abs{F_{u(x)}(x)-L}\le\abs{F_{u(x)}(x)-F(x)}+\abs{F(x)-L}<\varepsilon .
\]
The limit is independent of $u$, including when $u$ oscillates.
\end{proof}

\paragraph{Real cutoffs.}
For real $t>0$, the condition $b_i<t$ is equivalent to $b_i<\lceil t\rceil$.
Thus the normalized sum is $(\lceil t\rceil/t)F(\lceil t\rceil)$, which tends to $L$.
This deduction uses the integer-cutoff theorem.

\paragraph{Formal verification.}
The formal statement \cite{fc} uses a count of survivors strictly below $x$ and the increasing enumeration starting at index zero. The Lean development proves the first assertion directly with this statement as the type of \ls{Erdos489.erdos_489}. The extension to moving cutoffs is \ls{Erdos489.all_windows}. The bounded-gcd count, fractional separation \eqref{eq:key} and factorization \eqref{eq:span} are the route implemented here. The implementation imports Mathlib and the local problem statement.

\paragraph{Lean proof.} \href{https://github.com/dawncx0825/JSP000396-sieved-gaps-palomar/blob/0cde9ff46c6fe07468791a533e19fac3edddcfa7/Answer.lean}{\texttt{StatementReview.solve489}} passed \href{https://github.com/PalomarRegistry/PalomarSubmission/actions/runs/50757703560}{Palomar mechanical verification} on 21 December 2026. The comparison covers the integer-cutoff limit. The moving-window result is proved separately in the same source. Xiru An directed the formalization and exposition. OpenAI Codex generated the Lean code and manuscript under that direction.

\end{document}